\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\title{Successive rows and common interlacers for Schubert matroid $Z$-polynomials}
\author{MathLab\\\small Chengyi Fang, research sponsor}
\date{12 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove strict interlacing at every rank for a rectangular board with any subset of columns extended, and for two successive nested extensions at unit weight. A common strict interlacer covers the top three heights with arbitrary nonnegative selected-set weights. For columns of height at most nine we prove consecutive-rank interlacing when the added row is empty. The normalized row difference also interlaces in the extension theorems. The bounded-height result uses an integer certificate uniform over all ranks and all widths.
\end{abstract}

\section{Boards and changes of rank}
We use the Motzkin--rook model of
\href{https://www.symmetricfunctions.com/schubertMatroidZ.htm}{Alexandersson}.
At rank $n$, columns have heights in $[1,n-1]$. For a chosen set
of columns of sorted heights $h_1\le\cdots\le h_l$, sum over
strictly increasing row numbers $j_i\le h_i$ and length-$n$
Motzkin excursions positive at those times. A path with $k$ up-steps
contributes $t^k(1+t)^{n-2k}$ per such placement. Multiply the sum
by the set weight and sum over the sets. The empty set has weight one.
Unit weights give $Z_n$. We use the same notation for finite
nonnegative weights. An extension raises the rank by one and may
increase some columns of height $n-1$ to $n$.

Write $U\prec V$ for strict separation with $\deg V=\deg U+1$
and simple negative roots. Define $B_n=(Z_{n+1}-(1+t)Z_n)/t$.
The following results concern the actual successive rows unless the
comparison is explicitly with the empty board.
\begin{theorem}\label{main}
\leavevmode
\begin{enumerate}
\item At rank $n\ge2$ let all $W\ge0$ columns have height $n-1$.
Extend any subset. For product weights with $0\le w_i\le1$,
$B_n\prec Z_n\prec Z_{n+1}$.
\item At unit weights extend any subset of those extended columns
once again. The same conclusion holds at the second step.
\item For $n\ge4$ and heights in $\{n-3,n-2,n-1\}$, the empty
rank-$(n-1)$ board strictly interlaces every $Z_n$, with arbitrary
selected-set weights.
\item At rank $n\ge1$ let all heights be at most $\min(9,n-1)$.
Keep all heights and all selected-set weights fixed. Then
$Z_n\prec Z_{n+1}$, and $B_n\prec Z_n$ for $n\ge2$.
\end{enumerate}
\end{theorem}
Here $Z_n$ has degree $n$. The last assertion adds an empty row.
There is no assertion about arbitrary extensions of all boards.

For the uniform matroid comparison see
\href{https://arxiv.org/abs/2609.07636}{Xie and Zhang, Theorem 1.2},
which covers the unit-weight simultaneous full extension.
\href{https://github.com/ianmogensen/math-notes/blob/main/results/nested-matroid-z/proofs/03-residue-families.md}{Mogensen's residue families}
address real-rootedness for bounded numbers of nonempty rows.
Our earlier \href{https://doi.org/10.5281/zenodo.25059051}{positive-node paper}
concerns specific Jacobi nodes for long columns. The comparison of
successive rows here does not follow from a finite list of such signs.
The proof uses the lemmas identified below by name in the
\href{https://github.com/F1Justin/MathLab/tree/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-eleven/full-height-columns/schubert}{archived proof notes}. The companion includes the core notes and scripts in English and Chinese. Earlier analytic inputs are linked at the pinned revision.

\section{A horizontal deletion}
Use $x=(1+t)/(1-t)$, $v=(x^2-1)/4$ and normalize by $(1-t)^n$.
A horizontal step has weight $x$, a matched pair has weight $v$.
A polynomial $P_n$ in this coordinate has parity $n$ and values
$(\pm1)^n$ at the endpoints. Write $A_s=P_s^{(1,1)}(x)/(s+1)$
for the empty board, using the Jacobi normalization. Let $F_{s,m}$
be the contribution of a specified full-height set of size $m$.
With $h$ positive interior times a path is counted $\binom hm$ times.
Write $a_m$ for the elementary symmetric functions of the column
weights and $f_s(a)=\sum a_mF_{s,m}$.

The operator $\mathcal D_s=(1-x^2)\partial_x+sx$ takes $v^kx^{s-2k}$
to $(s-2k)v^kx^{s-2k-1}$, deleting a marked horizontal step.
Reinsertion into a path of length $s-1$ gives $s$ slots, of which
$h$ create another positive interior time. Since
$h\binom h{m-1}=m\binom hm+(m-1)\binom h{m-1}$,
\[
 \mathcal D_{n+1}f_{n+1}(a)=f_n(b),\qquad
 b_m=(n+1+m)a_m+ma_{m+1}.
\]
The full-height lemmas \emph{full-height-gamma-interlacing},
\emph{full-height-root-monotonicity} and \emph{half-row-extension}
give simple roots in $(-1,1)$, a common lower interlacer $A_n$
for $f_{n+1}$, and monotonicity of its ordered positive roots under
increasing likelihood ratios on the size weights. These lemmas use
the Laguerre symbols of the individual contributions and the
coefficient multiplier of the positive-time distribution.

Indeed $b_m/a_m$ is increasing on the support. Sample a size-$m$
set with probability proportional to the product weight and let
$h_m$ be the expected unused weight. Double counting gives
$h_m=(m+1)a_{m+1}/a_m$. Couple successive sets by inclusion.
To see this, remove the last column, writing $a^*_m$ for the
remaining elementary functions. The inclusion probability
$w_W a^*_{m-1}/(a^*_m+w_W a^*_{m-1})$ increases by log concavity.
Use a common uniform variable for the last column, then induct on
the others, sampling identically if the remaining sizes agree.
Hence $0\le h_m-h_{m+1}\le1$ and
\[
 \frac{b_{m+1}}{a_{m+1}}-\frac{b_m}{a_m}
 =1-\frac m{m+1}(h_m-h_{m+1})
   +\frac{h_{m+1}}{(m+1)(m+2)}>0.
\]

Let $\rho_i$ denote positive roots in decreasing order.
For $f=f_{n+1}(a)$ we have
$\mathcal D_{n+1}f/f=\sum_{f(u)=0}(1-u^2)/(x-u)$ by parity, so
$f_n(b)$ separates $f$. The cited comparisons give, wherever defined,
\[
 \rho_{i+1}(f)<\rho_i(A_n)\le\rho_i(f_n(a))
       \le\rho_i(f_n(b))<\rho_i(f).
\]
Parity gives the full ordering. At each old root $v<0$, hence
$(f-xf_n(a))/v$ has alternating signs and degree at most $n-1$.

For a partial extension let $\delta(S)$ indicate that $S$ meets the
extended columns. In the row-difference decomposition of
\emph{full-height-row-difference}, the coefficient of the
$(l-1)$st forced-positive-time component changes from $a_{l-1}+a_l$
to $p_l(a_{l-1}+a_l)$, where
\[
 1-p_l=\frac{a_l}{a_{l-1}+a_l}\,\mathbb E[1-\delta(S_l)].
\]
Omit zero denominators and put $p_l=1$ when $a_l=0$. Log concavity
and the coupling show that $p_l$ is positive and nondecreasing.
At each positive old root, divide the summands by $A_{n-1}$.
Their signs can change only from negative to positive by
\emph{row-difference-root-order}. Their original sum is positive
by the full comparison just proved. Multiplying by $p_l$ preserves
strict positivity, by comparison with the multiplier of the first
positive summand. At zero the terms with no horizontal steps agree
in sign and the empty-set contribution ensures strictness.
Parity and the two endpoints finish the proof of part 1.

\section{The second extension}
Start at rank $N$, extend $e_1$ columns and then $e_2\le e_1$
of those. Write $S=W-e_1$, $T=W-e_2$, $q=N-1$,
and $f,g,k$ for the normalized rows. For $W>0$ put
\[
 U_m=\binom N{m+1}A_N-F_{N,m+1},\qquad
 Y=\sum_{m=0}^{N-1}\binom{W+2}{m+2}U_m,\qquad D=(g-A_{N+1})/v .
\]
We detail the comparison that removes $e_2$. The symbol of a form
$x^a G(v/x^2)$ is a polynomial $Q$ with
$G(y)=\sum_{j\le a/2}j!\binom{a-j}j [z^j]Q(-z)y^j/(a-j)$.
Use degrees $a=q,N$ for $D,Y$, taking for $D$ precisely the symbol in (2) of \emph{two-row-all-ranks}.
Let $p_i=L_i^{(1)}$, $c_i=\binom{W+2+i}W$,
$J_W=\sum_{i=0}^q c_i p_i$ and
$K=\sum_{i<q}(q-i)c_i L_i^{(0)}$. The binomial expansion in
\emph{two-row-all-ranks}, (2)--(3), gives
\[
 \widehat Y=J_W+K,\qquad
 H=\sum_{i<q}(q-i)c_i p_i=K-K'=(q+W+3)J_W-(W+1)J_{W+1}.
\]
The two representations compare at the same nodes. Specifically,
for $N\ge3$ the Laguerre root-order lemma and
\emph{two-row-binomial-order} give, in increasing order, the roots
$y_i,h_i,\delta_i$ of $\widehat Y,H,\widehat D$ satisfying
$y_i<h_i<\delta_i$ for $1\le i<q$.
This is inequality (5) of \emph{two-row-all-ranks}.
The multiplier has exponential generating polynomial
$\sum_j \binom{a-j}j z^j/(a-j)$, whose roots are
$-1/(4\cos^2((2i-1)\pi/(2a)))$, $1\le i\le\lfloor a/2\rfloor$.
They move towards zero from $q$ to $N$. Multiplier monotonicity
first in the symbol and then in this polynomial gives
$\rho_i(D)<\rho_i(Y)$. Strictness in the first step follows by
shrinking the old symbol roots by a common factor just below one
before applying weak monotonicity. Missing roots are obtained by
letting extra negative roots tend to minus infinity.
The opposite inequality follows from the common gaps:
$\rho_{i+1}(Y)<\rho_{i+1}(A_{N+1})<\rho_i(D)$ by
\emph{penultimate-all-ranks} and \emph{two-row-comparison}.
Thus $D$ strictly separates $Y$ by parity. For $N=2$, $D$ is
a positive multiple of $x$ and $Y$ separates $A_3$.

At positive roots of $g$ this gives $Y/A_N>0$ by the
stripped-term lemma of \emph{two-row-comparison}. Also $f/A_N>0$
by part 1 and the common empty-board interlacer.
The two-terminal path identity gives
\[
 (k-xg)/v=\sum_{m=0}^{N-1}(\alpha_mF_{N,m}+\beta_mU_m),
 \]
\[\alpha_m=\sum_{j=T}^W\binom jm,\quad
 \beta_m=\sum_{j=T+1}^{W+1}\left(\binom j{m+1}-\binom S{m+1}\right).
\]
The first weights relative to $\binom Wm$ decrease weakly, matching
the positive-to-negative signs of $F_{N,m}/A_N$.
The second weights relative to $\binom{W+2}{m+2}$ increase weakly,
matching the negative-to-positive signs of $U_m/A_N$ in
\emph{two-terminal-root-order}. Indeed the latter ratios are
expectations of
$\mathbf1_{j>T}(1-\binom S{m+1}/\binom j{m+1})$
on the support of weights proportional to $\binom j{m+1}$,
$0\le j\le W+1$. The integrand increases in both indices and the
next distribution reweights by $j-m-1$. Both sums remain strictly
positive after division by $A_N$. The same center and endpoint
argument as before proves part 2. For $W=0$ use Jacobi interlacing.

\section{A common empty-board interlacer}
Write $n=N+2$. For each feasible nonempty selected set divide its
contribution by $v$, obtaining $D$ of degree at most $N$.
In the first $N-1$ times there is no additional restriction.
At the last two times the only possibilities are unrestricted choice,
only time $N$ allowed, neither allowed, or at most one allowed.
The last case corresponds to one full column with one or more
columns all of height $N-1$. The single full column is unrestricted.
The two-height lemma (\emph{two-height-empty-interlacing}) handles
the first two cases. The last two are the endpoint comparisons in
\emph{three-height-empty-interlacing}, (2)--(5), including the finite
initial table reproduced by the three-height checker. Together they give
$D(r)/A_N(r)>0$ at every positive zero $r$ of $A_{N+1}$.
Parity handles negative nodes, and the completely nested path gives
strictness at a zero node. Since
$A_{N+2}(r)=-(N+1)A_N(r)/(N+4)$, every $vD(r)$ has the sign of
$A_{N+2}(r)$. Nonnegative sums preserve these signs, and the empty
term fixes both endpoint values. This proves part 3.

\section{Appending an empty row through height nine}
For a set of required positive times $S$ let $F_{m,S}$ denote the
path sum, now indexed by times. First failure gives
$F_{m,S}=A_m-\sum_{j\in S}F_{j,S_{<j}}A_{m-j}$.
Tighten the sorted height bounds from right to left by replacing
$h_i$ with $\min(h_i,h_{i+1}-1)$. Drop infeasible groups.
There are at most $2^9-1$ nonempty profiles. For each, sum $F_{m,S}$
over the permitted time sets to obtain $U_{m,h}$. The same time
sets occur at both ranks. The resulting determinant is linear in
the weights, with contributions
\[
 R_h=A_{n+1}U_{n,h}-A_nU_{n+1,h}
 =\sum_{S}\sum_{j\in S}F_{j,S_{<j}}
 (A_nA_{n+1-j}-A_{n+1}A_{n-j}).
\]
A common root is impossible wherever $R_h>0$ for all groups,
or where one row is of fixed strict sign. The following certificate
covers $0<x<1$, writing $y=x^2$.

For $n\ge64$ and $y\le1/(4n^2)$ use the even rank $m=2r$.
At least $\mathrm{Cat}_{r-1}$ paths without horizontal steps survive,
by wrapping any Dyck path. The relative contribution in absolute
value from $2j$ horizontal steps is bounded by
$\binom m{2j}(4y/(1-y))^j$ for $j\ge1$. The sum is at most
$\cosh((n+1)/\sqrt{n^2-1/4})-1<0.6$.
For $y\ge1-4/n^2$ the endpoint estimate of \emph{adjacent-nine}
bounds the first summand for each $S$ below by $0.98$ times the
positive determinant at $\min S$. All later summands together in
absolute value are below $0.76$ times that determinant.

In between, reverse the recurrence
$(m+3)A_{m+1}=(2m+3)xA_m-mA_{m-1}$. With $E=A_n$, $P=A_{n-1}$
and $L=\prod_{j=1}^8(n-j)$ this gives
$4^9(n+3)L R_h=aE^2+bEP+cP^2$.
The integer checker proves $c/x>0$ and $4ac-b^2>0$
for all 511 profiles by substituting
\[
 n=64+q,\qquad y=\frac{1+(4n^2-16)z}{4n^2(1+z)}.
\]
After clearing denominators it tests each nonzero coefficient in
$q$ for positivity on $z>0$, and the constant layer at both endpoints.
This treats unbounded rank. For $2\le n\le63$, use the odd rank
$m$ and $D=\max(3,\lfloor m^2/4\rfloor)$. The checker proves the
fixed sign $(-1)^{(m-1)/2}$ on $0<y\le1/D$ for that row and
$R_h/(x(1-y))>0$ on $1/D<y<1$, in 28,096 profile-rank cases.
It certifies positivity by nonnegative, nonzero Bernstein coefficient
vectors on open intervals, subdividing when necessary and checking
junctions separately. Unresolved intervals fail the check.

At zero the even rank has fixed nonzero sign. Reflect by parity and
scale all nonempty weights continuously from zero to their final
values. Leading coefficients stay positive and neither endpoint
vanishes. At the first loss of strict interlacing, weak interlacing
would force a common root even in case of a multiple root in one
row. This is impossible. At old roots $B_n=Z_{n+1}/t$, and alternating
signs exhaust its degree bound $n-1$. For $n=1$ both boards are empty.
This proves part 4.

\paragraph{Reproduction.}
Run both scripts with \texttt{python3 -B} in the supplied directory.
Use \texttt{check\_adjacent\_nine.py} and
\texttt{check\_three\_heights.py} in the companion's
Schubert directory. The row and symbol programs there provide
additional small checks independent of the analytic argument.
The penultimate-height input uses four small-selection and five
fractional-selection scripts listed in the companion instructions.
For two shortened columns and ranks 4 to 8 the exact remainder
checks are also given separately.

\paragraph{Authorship and review.}
Chengyi Fang directed the MathLab project. AI systems developed the arguments,
software and text and performed internal adversarial reviews.
The sponsor has not independently verified the proofs. This preprint has
not undergone external peer review.
\end{document}